\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\numberwithin{equation}{section}
\usepackage[a4paper,textwidth=427pt,textheight=731pt,top=57pt,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An S3-cover compatible with Frobenius correspondences at infinitely many primes},pdfauthor={Lucas Duchet-Annez}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\title[An \(S_3\)-cover compatible with Frobenius correspondences]{An \(\boldsymbol{S_3}\)-cover compatible with Frobenius correspondences at infinitely many primes}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\subjclass[2020]{14H30, 14G17, 11G05}
\keywords{Frobenius correspondences, compatible covers, elliptic curves, specialization}
\date{}
\begin{document}
\begin{abstract}
We construct a four-punctured projective line over a number field and a connected \(S_3\)-cover that has isomorphic pullbacks along a family of correspondences reducing to Frobenius and its transpose. The construction works at a degree-one place above every prime congruent to \(-1\) modulo \(36\). The correspondence at \(107\) bounds the order of any compatible geometric Galois group by six. Consequently the maximal compatible quotient for the correspondence at \(107\), for the two correspondences at \(71\) and \(107\), and for the whole family, is \(S_3\).
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

A correspondence on a punctured curve imposes a condition on its finite étale covers: the two pullbacks must be isomorphic. A nonabelian compatible cover for several correspondences requires actual isomorphisms in characteristic zero, not just agreement at their special-fibre crossings. We construct such a cover by building the correspondences on a curve with a diagonal group action, and then taking the quotient. This produces all the required pullback isomorphisms. An intersection inequality shows that the resulting finite quotient is maximal.

Here are the conventions. Let \(X\) be a smooth projective curve over a number field \(K\), \(B\) a reduced divisor, and \(U=X\setminus B\). A correspondence is a pair \(s,t:C\rightrightarrows X\) of finite maps from a smooth geometrically connected projective curve, jointly birational onto their image. We require \(s^{-1}(U)=t^{-1}(U)\), and denote this open subset by \(C^\circ\). A cover of \(U_{\overline K}\) is compatible with the correspondence if its two pullbacks to \(C^\circ_{\overline K}\) are isomorphic as finite étale covers, without requiring a prescribed equivariance. For a Frobenius correspondence at a degree-one place above \(p\), we require a proper flat normal model of \(C\) over the local discrete valuation ring with a reduced special fibre consisting of two smooth components. The maps take these components isomorphically to the graph of \(p\)-power Frobenius on \(X_{\F_p}\) and to its transpose. We do not require the model to embed in the product.

\begin{theorem}\label{thm:main}
Let \(E:y^2=x^3-x\), choose \(T\in E[3](\overline\Q)\setminus\{0\}\), and set \(K=\Q(T)\). Let \(G\) be generated by translation by \(T\) and by inversion. The quotient \(X=E/G\) is isomorphic to \(\PP^1_K\). Let \(B\) be the four branch points of \(E\to X\), and let \(Y\to U=X\setminus B\) be the induced étale \(G\)-torsor. Then:
\begin{enumerate}
\item for every prime \(p\equiv-1\pmod {36}\), one can choose a degree-one place of \(K\) above \(p\) and a Frobenius correspondence at that place with which \(Y\) is compatible;
\item every connected geometric Galois cover compatible with the correspondence at \(107\) has degree at most six;
\item the maximal compatible geometric quotient for the correspondence at \(107\), the pair at \(71\) and \(107\), and the family in \textup{(1)}, is \(G\simeq S_3\), and is realized by \(Y\).
\end{enumerate}
Moreover, the two pullbacks of \(Y\) are geometrically connected and the isomorphism between them is unique if required to be \(G\)-equivariant.
\end{theorem}

The local crossing and intersection methods in \cite{DA} give, in particular, a genus-two example with a compatible quadratic cover. The present example uses one connected centre-free nonabelian cover over a common number field at distinct rational primes. Its construction uses a normalized Weil-function identity to prescribe compatible restrictions on twelve marked axes. The upper bound uses an inertia-sensitive form of the same Hodge-index argument. No relation is imposed between the gluings belonging to different primes.

\section{The marked torsor and the special divisor}

\subsection{The marked quotient}
Write \(\pi:E\to X\) for the quotient. The two generators of \(G\) have orders three and two, and inversion conjugates the translation to its inverse. The fixed points of the three transpositions have union
\[
Z=E[2]+\langle T\rangle.
\]
These are twelve distinct \(K\)-rational points; each has stabilizer of order two. The quotient factors as the isogeny with kernel \(\langle T\rangle\), followed by the quotient of its elliptic target by inversion. Thus \(X\simeq\PP^1_K\), the image \(B\) consists of four points, and \(Y=E\setminus Z\to U\) is a connected \(G\)-torsor.

We check the residue fields used below. The \(x\)-coordinates of the nonzero \(3\)-torsion points are given by the \(3\)-division polynomial \cite[Chapter III, \S4]{Silverman}:
\[
x^4-2x^2-\tfrac13.
\]
There are no rational roots, as the two possible values of \(x^2\) are not rational. In a factorization into monic quadratics the linear coefficients must be opposite. If they are nonzero the constant coefficients must coincide, contrary to their product being \(-1/3\). If they are zero, the factorization would give rational values of \(x^2\). The polynomial is therefore irreducible. For any root \(a\), the norm of \(a^3-a\) from \(\Q(a)\) is \(-16/27\): the norms of \(a\) and \(a^2-1\) are \(-1/3\) and \(16/9\), respectively. The norm is not a rational square, so adjoining the \(y\)-coordinate doubles the degree. Consequently the eight nonzero torsion points form a single Galois orbit.

For a prime \(p\equiv-1\pmod {36}\), pairing \(x\) with \(-x\) in the quadratic-character point count gives Frobenius trace zero, because \(p\equiv3\pmod4\). Thus \(\lvert E(\F_p)\rvert=p+1\), which is divisible by three. Good reduction and finite étaleness of \(E[3]\) at \(p\) identify the action of an arithmetic Frobenius on the torsion with its action on the reduction. It has a fixed nonzero \(3\)-torsion point. By transitivity of the characteristic-zero orbit there is a place of \(K\) with residue field \(\F_p\). Fix one such place and write \(R\) for its local ring, \(k=\F_p\) for its residue field, and \(\varpi\) for a uniformizer. We use the same letters for the good integral models over \(R\) and their marked sections. They extend because the torsion orders are prime to \(p\); the marks remain distinct. The quotient \(E_R\to X_R\) is the quotient by the finite étale order-three translation subgroup followed by inversion, and \(X_R\simeq\PP^1_R\).

\subsection{The graphs and the line bundle}
Put \(d=p+1\), and write \(O\) for the origin of \(E_R\). Since
\[
\pi^*(\pi(O))=2[O]+2[T]+2[-T]\sim 6[O],
\]
the line bundle
\[
\mathcal L=\OO_{E_R}(dO)\boxtimes\OO_{E_R}(dO)
\]
is the pullback of \(\OO_{X_R}(d/6)\boxtimes\OO_{X_R}(d/6)\). Equip it with the induced linearization for the diagonal action of \(G\). In particular the stabilizer acts trivially on the fibre of \(\mathcal L\) at every point.

Let \(F=F_{E_k}\) be the \(p\)-power Frobenius endomorphism of \(E_k\). Its characteristic equation \cite[Chapter~V]{Silverman} gives \(F^2=[-p]\). Let
\(\Delta_F=\Gamma_F+\Gamma_F^{\mathrm t}\) as a reduced divisor on \(E_k^2\).
For a geometric point \(Q\) on either factor, the restriction of the divisor to the other factor is \(p[F^{-1}(Q)]+[F(Q)]\), where \(F^{-1}(Q)\) denotes the unique point of the geometric fibre. The sum of this divisor in the group law is zero, by \(F^2=[-p]\). Hence on every such fibre its line bundle is \(\OO_{E_k}(dO)\). This proves \(\OO(\Delta_F)\simeq\mathcal L_k\) by the see-saw principle. In this application one can see the principle directly: after twisting by \(\mathcal L_k^{-1}\), the line bundle is trivial on every geometric fibre of the first projection. Cohomology and base change in degree zero show that evaluation from the pullback of its direct image is an isomorphism. Triviality on a section of the projection makes this direct image trivial.

The divisor \(\Delta_F\) is invariant under diagonal \(G\), since the deck transformations are defined over \(k\). A section cutting out \(\Delta_F\) thus spans a character line. At a marked point \((P,P)\) fixed by a transposition its first nonzero term is a unit times the product of local parameters: \(F\) fixes \(P\) and its tangent map is zero, so the graph tangents are the two coordinate axes. The transposition acts by \(-1\) on both parameters and trivially on the line-bundle fibre. Its character on the section is therefore \(1\). The transpositions generate \(G\), so the section itself is \(G\)-invariant.

\section{Lifting with prescribed marked axes}

For each \(P\in Z\setminus\{O\}\), let \(f_P\) have divisor \(6[P]-6[O]\) on \(E_K\), normalized to leading coefficient \(1\) at \(O\) in a fixed integral parameter. As a section of \(\OO_{E_R}(6O)\), it extends and has precisely the relative divisor \(6[P]\). Indeed, its only possible extra divisor on the regular integral model is a multiple of the irreducible special fibre. Near \(O\) the normalized leading coefficient is a unit, forcing that multiple to be zero.

On each of the two axes labelled by \(P\) in \(E_R^2\), prescribe the section \(f_P^{d/6}\) of \(\OO_{E_R}(dO)\) in the natural trivialization of the fixed-coordinate fibre at \(P\ne O\). On each axis labelled by \(O\) use the section \(1\), with the fixed-coordinate fibre trivialized by the integral parameter. These prescriptions glue on the union of axes. At distinct \(P,Q\ne O\), the ratio \(f_P(Q)/f_Q(P)\) is a sixth root of unity by the normalized Weil-function formula \cite[Theorem 23.30]{Suth}; raising to \(d/6\), a multiple of six, makes it \(1\). At intersections involving \(O\) the two values agree by normalization, and at diagonal intersections they are both zero. These pointwise agreements suffice for gluing on the reduced union of the axes, since at every intersection the two axes have local equation \(uv=0\).

The prescribed restrictions and the restrictions of the special section cutting out \(\Delta_F\) have the same divisors: each has a single zero of multiplicity \(d\) at its marked point. Their ratios are constants on the respective axes. The constants agree at every off-diagonal grid point, where values are nonzero. The incidence graph of the axes with just these off-diagonal intersections is connected, so a common scalar makes the two systems of restrictions equal.

Let \(\mathcal A\) be the union of the marked axes over \(R\). The line bundle \(\mathcal L(-\mathcal A)\) is an exterior product whose two factors have degree \(d-12>0\) on elliptic curves. It has vanishing first cohomology on each fibre. Thus the prescriptions lift to a section of \(\mathcal L\), and reduction of global sections of \(\mathcal L(-\mathcal A)\) is onto. Correct the section by a lift of its error on the special fibre, so that it reduces to the chosen special section. Average over diagonal \(G\). The averaging is valid because \(6\) is invertible in \(R\). For each axis every term in the averaged restriction has the same prescribed relative zero divisor, up to a fibre trivialization. The averaged restriction is nonzero modulo \(\varpi\), so it still vanishes precisely along the corresponding marked point with multiplicity \(d\).

We may now vary the lift by \(\varpi\) times the pullbacks of sections of
\[
\OO_{X_R^2}\bigl(d/6-4,d/6-4\bigr)
\]
multiplied by the section cutting out the four marked axes in each factor on \(X_R^2\). These perturbations are invariant, vanish on the marked axes, and do not change the reduction. Their generic span surjects onto first jets away from the marked axes. Indeed \(d/6-4\ge1\), so the displayed line bundle separates first jets, and the quotient maps on the two unmarked factors are étale. In the affine parameter space of perturbations, the condition of a singular point at a given unmarked geometric point of the surface therefore has codimension three. The surface has dimension two, so those parameters admitting any such singular point lie in a proper closed subset after taking closure. The integral parameter tuples are Zariski dense in the generic parameter space. Choose one outside this subset.

Let \(\mathcal D\subset E_R^2\) be the resulting divisor. There are no other points on the marked axes than the twelve diagonal marks. At each such mark choose parameters \(u,v\) vanishing on the two axes. The two axis restrictions start in degree \(d\) with unit coefficients, and the coefficient of \(uv\) is a unit by reduction. Hence the diagonal marks are ordinary nodes on the generic fibre, with distinct tangents the axes. There are no other generic singularities.

\section{The model and the pullback isomorphisms}

The generic divisor is geometrically integral. Indeed, a geometric decomposition would be defined after a finite extension of the local fraction field. In the smooth ambient product after this base change the horizontal closures of the generic components are Cartier. Flatness and the multiplicity-one special fibre imply that a nontrivial decomposition would partition the two special graph components: every horizontal component has nonempty special fibre, and each graph occurs once. The two special graphs meet transversely at the fixed points of \(F^2\), precisely \(E(\F_{p^2})\), of cardinality \(d^2\). Constancy of the intersection number would then force \(d^2\) intersections counted with multiplicity on the generic fibre. Its only possible intersections between components are the twelve ordinary nodes, each with intersection multiplicity one. This is impossible.

Blow up the twelve marked node sections in the ambient product and take the strict transform \(\widetilde{\mathcal D}\). Near a marked section the two charts of the blowup are obtained by writing \(v=uw\) or \(u=vw\) and dividing the equation by \(u^2\) or \(v^2\). The unit coefficient of \(uv\) shows the strict transform is smooth over \(R\) near the two separated branches and meets the exceptional divisor transversely. It does not acquire a special-fibre component there. Away from these sections the strict transform is unchanged. It is flat with the same two reduced graph components on the special fibre, now separated at the marked points. It is normal: outside the blowups it is a hypersurface in a smooth \(R\)-scheme, so it satisfies Serre's condition \(S_2\); its smooth generic fibre and reduced special fibre give regularity at every codimension-one point. The charts at the blowups are already smooth. Geometric generic smoothness off the marked points was established in the lifting step.

At each of the two separated branches over a mark, the ramification indices of the two projections are \(1,p\) in one order or the other. One projection has degree one on the tangent line of the branch and hence index one. Its opposite branch has index \(d-1=p\) for the same projection, because the corresponding axis restriction has total intersection multiplicity \(d\). This proves the claim for both projections. The stabilizer of a separated branch has order two and acts by \(-1\) on its tangent parameter.

Take the quotient of \(\widetilde{\mathcal D}\) by diagonal \(G\), and write \(\mathcal C\) for it. This finite tame quotient exists for the projective model; invariants of the local rings commute with reduction since averaging by \(G\) is defined over \(R\). The quotient is normal and flat, with smooth geometrically connected generic fibre \(C\). The projections descend to maps to \(X_R\). They are finite: they are proper, and on both the generic and the special fibre no component is contracted. The reduced special fibre has exactly the two quotient graph components, and their maps are the graph of \(F_{X_k}\) and its transpose. On \(C\) the marked indices remain \(1,p\), because at each branch the quotient on the source and the quotient at the marked point of \(E\) both have index two. In particular the four marks have synchronized inverse-image supports.

The generic map \(C\to X^2\) is birational onto its image. To see this, for the upstairs divisor the stabilizer under \(G\times G\) is exactly diagonal \(G\): any stabilizer must also preserve its special divisor, and cannot interchange the two graphs because the two degrees on the factors are different. If \((g_1,g_2)\) preserves \(\Gamma_F\) it satisfies \(g_2 F=F g_1\) on the special fibre. As these deck maps are defined over \(k\) and \(F\) is surjective, this implies \(g_1=g_2\), first on the reduction and then on the characteristic-zero curve since the deck action specializes faithfully. Away from the axes the map \(E^2\to X^2\) is a \(G\times G\)-torsor. At a generic point of the image only the translates of the upstairs curve that coincide with it contribute to the degree of its map onto that image, proving birationality after quotienting by the diagonal stabilizer. The two projections \(C\to X\) have degree \(d\), as is also seen on the special fibre.

Over the unmarked open \(C^\circ\), the upstairs curve is a connected diagonal \(G\)-torsor. Its two projections induce equivariant maps to \(Y\) over the two maps \(C^\circ\to U\), hence equivariant isomorphisms with both pullbacks of \(Y\). Connectedness holds geometrically by geometric integrality of the upstairs divisor. For a connected \(G\)-torsor, an equivariant automorphism is a deck transformation commuting with the left \(G\)-action, and so belongs to \(Z(G)\). Since \(Z(S_3)=1\), the equivariant isomorphism between these two pullbacks is unique. The argument applies to every prime \(p\equiv-1\pmod {36}\); only the choices of the place and the correspondence vary with \(p\).

\section{The maximal compatible quotient}

We give the genus and intersection calculation, including the inertia correction in the estimate. Write \(D\subset X^2\) for the generic image of \(C\). Its bidegree is \((d,d)\), so \(D^2=2d^2\). On \(E^2\) the upstairs image also has square \(2d^2\), and its arithmetic genus is \(1+d^2\) by adjunction \cite[Chapter V, \S1]{Hartshorne}. Its twelve ordinary nodes give normalization genus \(d^2-11\). The normalization has precisely twenty-four ramified points for the degree-six map to \(C\), each of index two, since the diagonal action is free away from the marks. Riemann--Hurwitz gives
\[
g(C)=\frac{d^2}{6}-3.
\]
Equivalently, in the source model the two graphs meet at \(d^2\) geometric points before separating the twelve marks. The free diagonal quotient leaves \((d^2-12)/6\) crossings. The two components downstairs are rational, giving the same genus. These are the crossings in the model, not necessarily all the intersections in its image in \(X_k^2\).

\begin{lemma}\label{lem:hodge}
Let \(V\to U_{\overline K}\) be a connected Galois cover of degree \(n\) compatible with an edge as in Section~1. Use the notation \(Z_V\to X_{\overline K}\) for its smooth compactification, \(\nu_b\) for its inertia orders over the marks \(b\), and \(\mu_c\) for the inertia orders in the common compactified pullback at points \(c\) over the marks. Write
\[
\chi(X,\nu)=2-2g(X)-\sum_b(1-\nu_b^{-1}),\qquad
\chi(C,\mu)=2-2g(C)-\sum_c(1-\mu_c^{-1}).
\]
If \(D^2>0\), then
\[
n\bigl((\deg s+\deg t)\chi(X,\nu)-\chi(C,\mu)\bigr)\le D^2.
\]
\end{lemma}
\begin{proof}
This is the exponent-sensitive form of the argument of \cite[Section 2]{DA}. Work over \(\overline K\). An isomorphism of the two pullbacks gives one finite étale cover of degree \(n\) of \(C^\circ\) with maps to the two copies of \(V\). Its image in \(Z_V^2\) is a reduced divisor \(D'\). The map to the reduced image is generically one-to-one, since \(C\to D\) is birational and the pullback is determined over \(C^\circ\) by its first \(V\)-coordinate. Thus for \(f:Z_V^2\to X^2\) we have \(f_*D'=nD\). This reasoning includes every component of a disconnected common pullback. By the projection formula, \(D'\cdot f^*D=nD^2\) and \((f^*D)^2=n^2D^2\). Since \(f^*D\) has positive square, Hodge index gives \(D'^2\le D^2\) \cite[Chapter V, \S1]{Hartshorne}.

Let \(\widetilde D'\) be the normalization, allowing a disjoint union of curves. The normalization sequence and adjunction give
\[
-\chi_{\rm top}(\widetilde D')\le D'^2+K_{Z_V^2}\cdot D',
\]
where \(\chi_{\rm top}\) is the sum of \(2-2g\) on the smooth components. The two projection degrees of \(D'\) to \(Z_V\) are \(\deg s,\deg t\), by formation of the pullback. Therefore \(K_{Z_V^2}\cdot D'=-(\deg s+\deg t)n\chi(X,\nu)\) by Riemann--Hurwitz. Riemann--Hurwitz also gives \(\chi_{\rm top}(\widetilde D')=n\chi(C,\mu)\). The claimed inequality follows.
\end{proof}

For the constructed edge, \(\chi(X,\nu)=-2+\sum_{b\in B}\nu_b^{-1}\).
For each \(b\in B\), the two points over \(b\) have indices \(1,p\) for the first map. The pullback inertia at a branch of index \(e\) is \(\nu_b/\gcd(e,\nu_b)\), so
\[
\chi(C,\mu)=-\frac{d^2}{3}+\sum_{b\in B}\frac{1+\gcd(p,\nu_b)}{\nu_b}.
\]
The cover-isomorphism hypothesis ensures that the second map gives the same inertia at each branch; no extra restriction from that equality is needed for the inequality. Consequently
\begin{align*}
2d\,\chi(X,\nu)-\chi(C,\mu)
 &=\frac{d^2}{3}-4d+
 \sum_{b\in B}\frac{2d-1-\gcd(p,\nu_b)}{\nu_b}\\
 &>\frac{d^2}{3}-4d .
\end{align*}
At \(p=107\) we have \(d=108\). Lemma~\ref{lem:hodge} gives
\[
n<\frac{2d^2}{d^2/3-4d}=\frac{27}{4},
\]
so \(n\le6\).

To conclude, choose geometric base points and write \(\Pi=\pi_1(U_{\overline K})\). For an open normal \(N\subset\Pi\), the Galois cover with group \(\Pi/N\) has isomorphic pullbacks as unlabelled covers if and only if the two actions of \(\pi_1(C^\circ_{\overline K})\) on the regular \(\Pi/N\)-set have the same kernel. Indeed, each such restricted action is a disjoint union of transitive orbits of the same size, all with stabilizer the kernel. This condition is independent of the base paths and is closed under intersections of open normal subgroups. Let \(N_Y\) be the kernel of the constructed \(S_3\)-cover. Intersecting any common compatible kernel \(N\) with \(N_Y\) gives a common compatible cover of degree at most six. Since \(N_Y\) already has index six, we must have \(N_Y\cap N=N_Y\). Thus all common compatible Galois covers factor through \(Y\), proving maximality for the \(107\)-edge alone, for the pair, and for the whole family.

\end{document}